\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=26mm,headheight=23pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{iftex,amsmath,amssymb,amsthm}
\ifPDFTeX
 \usepackage[T1]{fontenc}
 \usepackage{lmodern}
\else
 \usepackage{fontspec,unicode-math}
\fi
\usepackage{xcolor,fancyhdr,titlesec,booktabs}
\definecolor{ink}{HTML}{132D40}
\definecolor{sea}{HTML}{006965}
\definecolor{lead}{HTML}{365467}
\definecolor{rulecolor}{HTML}{A7BABC}
\usepackage[unicode,colorlinks=true,citecolor=sea,urlcolor=sea,linkcolor=sea]{hyperref}
\hypersetup{pdftitle={Differential independence of rank-four Vafa\textendash{}Witten series at rational scales},
 pdfauthor={Rui Hao},pdfsubject={Joint differential algebraic independence, higher-depth mock modular forms}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\color{lead}\thepage}\renewcommand{\headrule}{}}
\titleformat{\section}{\sffamily\bfseries\large\color{ink}\raggedright}{\thesection}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\normalsize\color{sea}\raggedright}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 2pt}{5pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheoremstyle{main}{8pt plus 2pt}{7pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\HH}{\mathbb H}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}

\newcommand{\cR}{\mathcal R}
\newcommand{\cV}{\mathcal V}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{^{\mathsf T}}

\newcommand{\Klo}{K_{\leq 3}}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Res}{Res}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rot}{rot}
\DeclareMathOperator{\sgn}{sgn}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\bfseries\fontsize{9}{11}\selectfont\color{sea}NUMBER THEORY \quad / \quad DIFFERENTIAL ALGEBRA}
\hfill{\sffamily\small\color{lead}30 December 2026}\par
\vspace{7pt}
\noindent{\sffamily\bfseries\color{ink}\fontsize{21}{25}\selectfont
Differential independence of rank-four\\
Vafa\textendash{}Witten series at rational scales\par}
\vspace{7pt}
\noindent{\large Rui Hao}\par
\noindent{\small\color{lead}This is the thirty-fifth paper in the series \emph{Complex Geometry of Integers}.}\par
\vspace{4pt}
{\color{rulecolor}\hrule height .65pt}
\vspace{9pt}
\noindent\textbf{Abstract.}
We consider the rational-weight Vafa\textendash{}Witten numerators of the projective plane in the slope-stack convention. Assuming the blow-up and ordered stack identities in ranks one to four, we prove that the three distinct rank-four components at any finite set of positive rational dilations are jointly differentially algebraically independent over the differential field generated by \(q\), all rational dilations of \(\eta\) and the \(A_2\) theta series, and the dilated rank-two and rank-three numerators. Gaussian smoothing recovers the rational logarithm by a cyclic average of correlated bridge probabilities. At a common cusp the top terms are two explicit families of triple integrals. We prove that a graded jump respects all relations of the underlying analytic germs. A triple Lie bracket then removes products of lower-depth terms. The matrix on finite jets factors into a triangular arithmetic matrix and Vandermonde blocks.
\par

\section{The family and the assertion}\label{sec:intro}

Put \(q=e^{2\pi i\tau}\), \(w=e^{2\pi iz}\), with \(\tau\in\HH\), and use
\(D=(2\pi i)^{-1}\partial_\tau=q\partial_q\). We retain the rational
multiple-cover weights. If \(h_{N,\mu}\) denotes the refined logarithm
specified in Section~\ref{sec:input}, set
\begin{equation}\label{eq:numerator}
 V_{N,\mu}(\tau)=\eta(\tau)^{3N}\lim_{z\to0}(w-w^{-1})h_{N,\mu}(\tau,z),
 \qquad V_{1,0}=1 .
\end{equation}
Here \(\mu\) is the first Chern number modulo \(N\). The convention
\(w\to1\) and the factor \(\eta^{3N}\) matter for the intermediate
formulas. We prove existence of the limit below.

Inside the field of formal Puiseux series over \(\CC\), use the
differential field
\begin{equation}\label{eq:field}
 \Klo=\CC(q)\big\langle
 \eta(u\tau),\,\Theta(u\tau),\,V_{2,\nu}(u\tau),\,V_{3,\nu}(u\tau)
 \ \big|\ u\in\QQ_{>0}\big\rangle_D ,
\end{equation}
where each rank uses all its flux classes and
\[
 \Theta(\tau)=\sum_{a,b\in\ZZ}q^{a^2+ab+b^2},\qquad
 \eta(\tau)=q^{1/24}\prod_{n\ge1}(1-q^n).
\]
Every expression in this field uses only finitely many generators
and ordinary field operations on their derivatives.

\begin{thm}\label{thm:main}
Assume \eqref{eq:blow} and \eqref{eq:ordered} in ranks one
through four. For every nonempty finite \(S\subset\QQ_{>0}\) and
every integer \(R\ge0\), the family
\begin{equation}\label{eq:result}
 \left(D^k\big[V_{4,\mu}(d\tau)\big]\right)_{
 d\in S,\ \mu\in\{0,1,2\},\ 0\le k\le R}
\end{equation}
is algebraically independent over \(\Klo\).
\end{thm}

In particular the differential transcendence degree contributed by
these dilations is \(3|S|\). The derivatives act on the composites.
Flux \(3\) gives the same function as flux \(1\). The explicit field
in \eqref{eq:field} is part of the assertion. Passing to a general
field generated by all objects of smaller depth would require further
information about its generators.

\subsection{Context and proof strategy}
A product of two single integrals splits into a sum of
two ordered double integrals. Thus a representation with three
integrations need not give a function outside the field of shorter
periods. Theorem~\ref{thm:main} separates the three fluxes even in the
presence of derivatives and overlapping dilations.

\paragraph{Two scales at flux zero.}
Consider \(V_{4,0}(\tau)\) and \(V_{4,0}(4\tau)\).
In the common frequency units of Section~\ref{sec:rank}, the first
family in \eqref{eq:trees} contains the triples
\[
 (16,2,6) \quad\text{and}\quad (64,8,24).
\]
At scale \(1\), the integer parameters \((m,n,k)=(1,1,1)\) and
\((2,2,2)\) give the two triples in this order. At scale \(4\),
\((1,1,1)\) gives the second triple again. The first triple cannot
occur at scale \(4\), since its second entry is \(2\) and every
positive second entry of this family at that scale is at least \(8\).

Take the two triples as rows and the scales \(1,4\) as columns.
For derivative order zero, after division by the row factors
in \eqref{eq:B}, the flux-zero submatrix is
\[
 \begin{pmatrix}4&0\\4&4\end{pmatrix}.
\]
Each \(4\) counts two simultaneous sign choices for \(m,n\) and
two independent choices for the sign of \(k\). Subtracting the
first row from the second isolates the contribution at scale \(4\).
Formula~\eqref{eq:C} counts these overlaps for arbitrary scales
and fluxes.

Manschot related the rank-three functions to iterated modular
integrals \cite{Miter}. For the numerator normalization compare
\cite[(4.20)]{AB}. The refined higher-rank completions of
Alexandrov, Manschot and Pioline \cite{AMP} motivate the form of the
recursion. We derive the coefficients from an ordered stack sum.
This also specifies the values at nonprimitive fluxes, where a choice
of boundary prescription affects the answer. See also the
discussion of stack invariants on walls in \cite[Section 1]{AC}.

Helminen \cite[Conjectures 8.2\textendash{}8.3 and Remark 8.4]{Hel}
proposed a commutator approach to higher depth. His rank-three
preprint \cite[Theorem 1.1]{HelThree} treats the two distinct
fluxes over a field of depth-one forms with holomorphic shadows.
In particular the descent of graded jumps, a finite-jet rank
test and a separate variable for the cusp Fourier expansion
already appear in \cite[Lemma 4.1, Proposition 5.1 and
Lemma 6.1]{HelThree}. Our argument adapts these ideas. For
general background on summability see \cite{Sauzin}.

We work directly with analytic germs of positive-power integrals.
A Laplace density proves uniqueness on this ring. The logarithm
of the jump makes the length-three operation a derivation on
arbitrary products. At rank four full splitting gives both a
chain and a pair of independent branches. At several scales a
smaller scale can contribute the very triple selected at a larger
one. We compute all such multiplicities in \eqref{eq:C}.
The field \eqref{eq:field} limits the scope of the theorem within
the general hierarchy proposed in \cite{Hel}.

There are two issues of passage between analytic and algebraic
objects. We first take the Gaussian limit of the entire signed kernel
and only then expand its boundary values. In the second passage, a
lateral analytic jump has to respect every relation among functions
before its homogeneous coefficients can be used as operators.
We prove this by separating the asymptotic power series from the
exponentially small parameter. The proof gives derivations on a
field of actual germs. The final return to the Puiseux series
uses a second, independent power series variable.

\section{Stack conventions and the integer lattice}\label{sec:input}
\subsection{Geometric input}
Let \(H\) be the pullback of the line class to the blow-up
\(\mathbb F_1\) of \(\PP^2\), let \(C\) be the exceptional divisor,
and put \(F=H-C\). We write \(S_{N,\mu,\lambda}\) for the
slope-semistable stack series at \(H\) with first Chern class
\(\mu H+\lambda C\), and \(P_{N,\mu}\) for the corresponding series
on the plane. Dependence on \((\tau,z)\) is usually suppressed.
We list the two inputs as identities of meromorphic generating
functions. Equivalently one can start with the ordered expression
below and assume its indicated factorization. In this reading only
the interpretation of the series involves moduli stacks.

The first input is the blow-up formula
\begin{align}
 S_{N,\mu,\lambda}&=B_{N,\lambda}P_{N,\mu},
 \label{eq:blow}\\
 B_{N,\lambda}
 &=\eta^{-N}\!\!\sum_{\substack{c\in\ZZ^N\\\sum c_j=\lambda}}
 q^{(\sum c_j^2-\lambda^2/N)/2}w^{\sum_j(2j-N-1)c_j} .
 \label{eq:exc}
\end{align}
It applies to all integer \(\mu,\lambda\), including imprimitive
classes. See Mozgovoy \cite[Corollary 7.7]{Moz} and
Manschot \cite[(4.6)]{Mapp}. In the latter formula set the
exceptional parameter equal to \(-\lambda\), translate the
zero-sum coordinates by \(\lambda/N\), and reverse their order.
Twisting by a line bundle gives flux periodicity on the plane.

For the second input use
\[
 \vartheta_1(\tau,z)=i\sum_{a\in\ZZ}(-1)^a
  q^{(a+1/2)^2/2}w^{a+1/2},\qquad
 H_n=\frac{i(-1)^{n-1}\eta^{2n-3}}
 {\vartheta_1(\tau,2nz)\prod_{j=1}^{n-1}\vartheta_1(\tau,2jz)^2}.
\]
Given an ordered composition \(\mathbf n=(n_1,\ldots,n_s)\) of \(N\),
put \(e=s-1\). The edges are indexed by \(1\le i\le e\). We use
single subscripts on \(P_i\) to denote prefix ranks. Set
\begin{equation}\label{eq:bridge}
 \begin{gathered}
 P_i=\sum_{j\le i}n_j,\quad L_i=P_i(N-P_i),\quad
 h_i=2(n_i+n_{i+1}),\\
 G_{ij}=\min(P_i,P_j)-P_iP_j/N,\qquad Gh=2L .
 \end{gathered}
\end{equation}
Indeed the inverse quadratic form is
\(\sum_{j=1}^s (x_j-x_{j-1})^2/n_j\), with \(x_0=x_s=0\).
Multiplication of its matrix by each column of \(G\) gives the
corresponding unit vector by taking the jump of the discrete slope.
Applying the same matrix to \(L\) proves the last identity in
\eqref{eq:bridge}. In particular \(G\) is positive definite for
\(e>0\).

Let \(\alpha_i=\{\mu P_i/N\}\in[0,1)\), \(s_i=\tau d_i+h_i z\).
The ordered stack formula is
\begin{equation}\label{eq:ordered}
 S_{N,\mu,\lambda}=
 \sum_{\mathbf n}\left(\prod_j H_{n_j}\right)
 \sum_{\substack{d\in\ZZ^e\\ P\tr d\equiv\mu+\lambda\pmod N}}
 q^{d\tr Gd/2} w^{-L\tr d}
 \prod_{i=1}^e \frac{e^{2\pi i\alpha_i s_i}}{1-e^{2\pi i s_i}} .
\end{equation}
Empty products are one and an empty vector must still satisfy the
congruence. This is \cite[(4.5), (4.7) and Proposition 4.1]{Mapp},
also recorded in \cite[(A.34)\textendash{}(A.36)]{BMP}.
In the notation \(bC-aF\), take \(a=-\mu\), \(b=\mu+\lambda\).
Write \(k_j\) for the integer labelling the \(j\)-th summand and
\(d_i=k_i-k_{i+1}\). The shift on edge \(i\) is
\(\{-\mu(N-P_i)/N\}=\alpha_i\). The constraint
\(\sum n_jk_j=\mu+\lambda\) fixes
\(k_s=(\mu+\lambda-P\tr d)/N\), giving the congruence.
The quadratic and linear exponents follow from the identities in
Section~\ref{sec:integer}.

We use the rational series determined by the fixed-slope logarithm
\begin{equation}\label{eq:log}
 h_{N,\mu}=\sum_{l=1}^N\frac{(-1)^{l-1}}{l}
 \sum_{\substack{r_1+\cdots+r_l=N,\ r_a>0\\M_a=r_a\mu/N\in\ZZ}}
                 \prod_{a=1}^l P_{r_a,M_a}.
\end{equation}
To see the convention, refine slope by the second Chern character
per unit rank. The filtration by this refined slope gives the product
of the corresponding stack series with constant terms one.
At fixed slope on the plane the normalized first Chern classes
agree. The discriminant exponent is additive and the skew pairing
vanishes. Thus the factors commute. After a rank and discriminant
cutoff one may take the logarithm and then remove the cutoff
coefficientwise. This gives the rational inversion of
\cite[Appendix A, (A.2)\textendash{}(A.3)]{BMP}. In particular the two-block
sign is negative, as in the explicit rank-two formula (A.37) there.
Equation~\eqref{eq:log} fixes our signs without relying on a choice
of sign for an unrefined integer invariant.

\subsection{The chamber expansion and the cut coordinates}\label{sec:integer}
Write \(Y=\Im\tau\), \(X=\Im z\), \(\beta=X/Y\),
\(\delta_i=d_i+\beta h_i\), \(D_i=\ind_{\delta_i<0}\), and
\(A(x)=\ind_{x\ge0}\). First work off the walls \(\delta_i=0\)
and away from poles of the vertex factors. Expanding the \(i\)-th
quotient in \eqref{eq:ordered} along the convergent half-line gives
the lattice sum with monomial and kernel
\begin{equation}\label{eq:monomial}
 \begin{gathered}
 p\in\ZZ^e+\alpha,\qquad
 M(d,p)=q^{d\tr Gd/2+d\tr p}w^{-L\tr d+h\tr p},\\
 K(p,d)=\prod_i\big(A(p_i)-D_i\big).
 \end{gathered}
\end{equation}
A zero coordinate belongs to the nonnegative half-line only.
This convention determines the boundary correction below.

With \(p_0=p_s=0\), put
\[
 m_j=n_j\mu/N-p_j+p_{j-1},\qquad c_j=n_jk_j-m_j,\qquad
 \rho_j=\sum_{a<j}n_a-\sum_{a>j}n_a .
\]
This is a bijection to integer lists with
\(\sum m_j=\mu,\ \sum c_j=\lambda,\ n_j\mid(m_j+c_j)\).
The inverse takes \(k_j=(m_j+c_j)/n_j\) and
\(p_i=P_i\mu/N-\sum_{j\le i}m_j\). Directly,
\begin{equation}\label{eq:balances}
 \begin{aligned}
 \frac12 d\tr Gd+d\tr p
 &=\frac12\left(\sum_j\frac{c_j^2}{n_j}-\frac{\lambda^2}{N}\right)
  -\frac12\left(\sum_j\frac{m_j^2}{n_j}-\frac{\mu^2}{N}\right),\\
 -L\tr d+h\tr p&=\sum_j\rho_j(c_j+3m_j).
 \end{aligned}
\end{equation}
For the first identity expand
\(d\tr Gd=\sum n_jk_j^2-(\mu+\lambda)^2/N\) and sum by parts.
For the second use \(\sum_{j\le i}n_j\rho_j=-L_i\) and
\(\rho_{i+1}-\rho_i=h_i/2\).

At a cut of ranks \(r,s\) with \(r+s=N\), let \(m,b\) be the
totals of \(m_j,c_j\) on the left. For this cut alone use \(p\)
for the scalar \(r\mu/N-m\). Define
\begin{equation}\label{eq:gap}
 \begin{gathered}
 g=rs/N,\qquad
 \Delta=\frac{p^2}{2g}=\frac{(Nm-r\mu)^2}{2Nrs},\qquad
 \Lambda=\frac12\left(\frac{b^2}{r}+
          \frac{(\lambda-b)^2}{s}-\frac{\lambda^2}{N}\right).
 \end{gathered}
\end{equation}
By \eqref{eq:balances} the cross factor between the two internal
monomials is \(q^{\Lambda-\Delta}w^{r\lambda-Nb+3Np}\).
Splitting the theta sum \eqref{eq:exc} at the same cut gives
\begin{equation}\label{eq:splice}
 \sum_{b\in\ZZ} q^\Lambda w^{r\lambda-Nb}
      B_{r,b}B_{s,\lambda-b}=B_{N,\lambda}.
\end{equation}
Absolute convergence follows already on the original positive
definite theta lattice.

\section{Gaussian smoothing and the logarithmic boundary}
For \(T\ge Y\) replace only \(K\) in \eqref{eq:monomial} by
\begin{equation}\label{eq:KT}
 K_T=\EE\prod_i(A(V_i)-D_i),\qquad
 V=p-\frac{3X}T L+\Xi,\qquad
 \Xi\sim\mathcal N\left(0,\frac{G}{4\pi T}\right).
\end{equation}
Denote the resulting stack sum by \(S^T\). Gaussian inequalities
in this section use real \(X=\Im z\). A direct estimate after
complexification is given in Appendix~\ref{app:dual}.

\begin{lem}[Joint boundary value]\label{lem:abel}
Off the walls and the poles of the vertex factors, \(S^T\)
converges absolutely for \(T\ge Y\), and
\begin{equation}\label{eq:abel}
 \lim_{T\to\infty} S^T_{N,\mu,\lambda}=B_{N,\lambda}h_{N,\mu}.
\end{equation}
The domination used for this limit is locally uniform in the
indicated parameters.
\end{lem}

\begin{proof}
\emph{Domination.}
Fix a composition with \(e>0\). Write \(H_0=G^{-1}\),
\(\|x\|_{H_0}^2=x\tr H_0x\), and
\(\xi=v-p+3XL/T\). The normalization of the density is
\(c_T=(2T)^{e/2}/\sqrt{\det G}\). On the support of the signed
integrand, \(\delta_i v_i\ge0\). The logarithm of its absolute
value including \(M\), apart from \(c_T\), is
\begin{align*}
 E={}&-\pi Yd\tr Gd+2\pi XL\tr d-2\pi Y\delta\tr v\\
    &+2\pi Y\delta\tr\xi-6\pi YX\delta\tr L/T
        -2\pi T\|\xi\|_{H_0}^2 .
\end{align*}
Retain a quarter of the last quadratic term. Completing the
square with the rest costs at most
\(2\pi Y^2\delta\tr G\delta/(3T)\). Since \(Gh=2L\), this gives
\begin{align*}
 E\le{}&-\pi Y(1-2Y/(3T))d\tr Gd
       +\pi X(2-10Y/(3T))L\tr d\\
 &-\frac{14\pi X^2}{3T}L\tr h-2\pi Y\delta\tr v
          -\frac{\pi T}{2}\|\xi\|_{H_0}^2 .
\end{align*}
There is a positive lower bound \(\kappa\) for the admissible
\(|\delta_i|\). Indeed each coordinate runs in a translate of the
integers, and on a compact set only finitely many integers can
approach a wall. Hence
\(\delta\tr v\ge\kappa\|v\|\). Use
\(\|v\|\ge\|p\|-\|\xi\|-3|X|\|L\|/T\).
The \(d\)-quadratic coefficient is at most \(-\pi Y/3\).
Absorbing the two linear terms leaves
\[
 E\le C-b\|d\|^2-b\|p\|-\frac{\pi T}{4}\|\xi\|_{H_0}^2
\]
for \(b>0\) independent of \(T\). The remaining Gaussian integrates
to \(8^{e/2}\) after multiplication by \(c_T\). In particular
\begin{equation}\label{eq:major}
 |M(d,p)|\,\EE\left|\prod_i(A(V_i)-D_i)\right|
 \le C' e^{-b\|d\|^2-b\|p\|}.
\end{equation}
All constants can be chosen on the stated compact sets.
Time derivatives on a compact time interval add only polynomial
factors to the density in the fixed \(v\) coordinates. The case
of no edges needs no integration.

\emph{Zero edges.}
Couple the random vectors using a single \(Z_0\sim\mathcal N(0,G)\)
by taking \(\Xi=Z_0/\sqrt{4\pi T}\). A nonzero coordinate of \(p\)
eventually determines its own sign almost surely. At a zero
coordinate the scaled threshold \(3XL_i\sqrt{4\pi/T}\) tends to
zero. Bounded convergence applies at each lattice point and
\eqref{eq:major} applies to the whole kernel in the lattice sum.
Only now expand using \(A(V_i)-A(p_i)\) as the correction. With
\(J_0=\{i:p_i=0\}\) the pointwise limit is
\begin{equation}\label{eq:expand}
 \sum_{J\subseteq J_0}(-1)^{|J|}\pi_J
       \prod_{i\notin J}(A(p_i)-D_i),\qquad
 \pi_J=\Pr((Z_0)_i<0\ \text{for all }i\in J).
\end{equation}
In particular \(\pi_\varnothing=1\). This is a marginal
probability. There is no conditioning on the unmarked coordinates.
Each expanded sum converges absolutely, since
\(\delta_i p_i\ge0\) on the uncut support and \(p_i=0\) at a cut.
Thus the monomial itself has Gaussian decay in \(d\) and
exponential decay in the uncut \(p\)'s there.

\emph{Cyclic probability.}
Cut at \(J\) to give \(l=|J|+1\) blocks of ranks
\(r=(r_1,\ldots,r_l)\). Write \(R_j=\sum_{a\le j}r_a\).
If \(X_a\) are independent centered normals of variances \(r_a\),
put
\[
 U=\sum_a X_a,\qquad
 B_j=\sum_{a\le j}(X_a-r_a U/N),\qquad B_0=B_l=0 .
\]
The covariance of the interior values is
\(\min(R_i,R_j)-R_iR_j/N\), the principal submatrix of \(G\) at
the cuts. Thus \(\pi_J=\pi(r)\) depends only on these ranks.
The \(l\) values \(B_0,\ldots,B_{l-1}\) are almost surely distinct,
since the variance of a difference spanning mass \(m\) is
\(m(1-m/N)>0\). Starting the cyclic path at its unique maximum
makes every interior partial sum negative. No other start does.
The projected increments rotate in law with their variances, so
\begin{equation}\label{eq:rotation}
 \sum_{a=0}^{l-1}\pi(\rot^a r)=1 .
\end{equation}
This counts starting positions even when some rotated tuples agree.

\emph{The weight of an ordered tuple.}
A block has \(m\)-total \(M_a=r_a\mu/N\) by telescoping the two
zero endpoints. Thus \(M_a\) must be integral. For fixed
\(b_a=\sum_{\text{block }a}c_j\) with \(\sum b_a=\lambda\), the
local lists in Section~\ref{sec:integer} reconstruct their \(k\)'s
independently. Concatenating them fixes each missing \(d_i\) as
the difference of the adjacent endpoint values. Put zero in the
missing \(p_i\)'s. Each shift of an internal \(p\) changes by the
integer sum of preceding \(M_a\)'s. The uncut \(h_i,D_i\) are
unchanged. Cutting is the inverse construction. A zero coordinate
that was left unmarked remains an ordinary internal coordinate.

Let \(\rho_a^{r}\) be the left minus right rank of block \(a\).
Subtracting all internal exponents from \eqref{eq:balances}
leaves
\[
 \frac12\left(\sum_a b_a^2/r_a-\lambda^2/N\right),\qquad
 \sum_a\rho_a^{r}(b_a+3M_a)=\sum_a\rho_a^{r}b_a .
\]
Indeed \(M_a/r_a=\mu/N\) and \(\sum_a\rho_a^{r}r_a=0\).
For each ordered list of internal compositions there is exactly
one concatenation with designated cuts. Summing the internal
compositions first and then the \(b_a\)'s, the remaining weight is
\begin{align}
 F(r)&=\sum_{\sum b_a=\lambda}
 q^{(\sum b_a^2/r_a-\lambda^2/N)/2}w^{\sum_a\rho_a^{r}b_a}
                 \prod_a S_{r_a,M_a,b_a}\notag\\
 &= B_{N,\lambda}\prod_a P_{r_a,M_a}
 \label{eq:blockweight}
\end{align}
by \eqref{eq:blow} and repeated use of \eqref{eq:splice}.
This is the step that makes the weight cyclically invariant.
The set of admissible \(r\)'s is closed under rotation. Thus
\(\sum_r F(r)\pi(r)=l^{-1}\sum_r F(r)\) by \eqref{eq:rotation}.
Restoring \((-1)^{l-1}\) and summing over \(l\) gives
\eqref{eq:abel} by \eqref{eq:log}.
\end{proof}

\begin{rem}\label{rem:prob}
The three orders of \((1,1,2)\) have probabilities
\(1/4+\arcsin(\rho)/(2\pi)\) with correlations
\(1/\sqrt3,1/3,1/\sqrt3\), respectively. These values follow
by taking the angular measure of the two negative half-planes
after whitening a bivariate Gaussian. At \(\mu=0,\lambda=1\),
rotating \((r,b)=((1,1,2),(1,0,0))\) one step to the left changes
the cross factor \(w^{-3}\) into \(w^3\).
Averaging before the sum in \eqref{eq:blockweight} would lose
the weight information.
\end{rem}

\section{Recursion, inversion and removal of poles}\label{sec:completion}
\subsection{Differentiation in time}
Use the scalar cut notation of \eqref{eq:gap}. A single positive
half-line probability and its time derivative are
\begin{equation}\label{eq:Phi}
 \begin{aligned}
 F_{r,m}(T)&=\Phi\big(\sqrt{4\pi T/g}\,(p-3Xrs/T)\big),\\
 F'_{r,m}(T)&=\frac{p+3Xrs/T}{\sqrt{2gT}}
            \exp\big(-2\pi T(p-3Xrs/T)^2/g\big),
 \end{aligned}
\end{equation}
with \(\Phi\) the standard normal distribution function.
Normalize the whole Gaussian to have fixed covariance \(G\).
Differentiating the moving faces of its integration region gives
the sum over the faces of the marginal derivative times the
conditional expectation of the remaining factors. Indeed, in
each coordinate the difference of the two values of \(A-D_i\)
across the face is one. The Gaussian density is smooth, and
intersections of two faces contribute zero to the first derivative.

For \(j<i<k\), \(G_{jk}=G_{ji}G_{ik}/G_{ii}\). Under the condition
\(V_i=0\), the two sides are thus independent. On the left subtract
\(P_j/r\) times the \(i\)-th mean from the \(j\)-th mean. The
new \(p_j,L_j\) are \(P_jm/r-\sum_{a\le j}m_a\) and \(P_j(r-P_j)\).
On the right subtract the multiple \((N-P_j)/s\), giving prefix
\(P_j-r\) and right total \(\mu-m\). The two Schur complements
are the bridge matrices of the subintervals.

The list bijection of Section~\ref{sec:integer} at a marked edge
therefore gives
\begin{equation}\label{eq:time}
 \partial_T S^T_{N,\mu,\lambda}
 =\sum_{r+s=N}\ \sum_{m,b\in\ZZ}
 F'_{r,m}(T) q^{\Lambda-\Delta}w^{r\lambda-Nb+3Np}
         S^T_{r,m,b} S^T_{s,\mu-m,\lambda-b}.
\end{equation}
All two-part splits in this paper are ordered and positive.
For the face sums one can also verify absolute convergence
before regrouping. The two conditional sums of absolute values
are uniformly bounded in their fluxes at fixed time, by
\eqref{eq:major} and the period \(r\) or \(s\) in each integer
label. In \(b\) there is a positive definite Gaussian. In \(p\)
the exponential factor is bounded by
\(\exp(-(4\pi T-2\pi Y)\Delta+O(|p|+1))\), up to a
polynomial from \eqref{eq:Phi}. These bounds are uniform on
compact time intervals.

Starting at \(h^T_{1,\mu}=h_{1,0}\), define
\begin{equation}\label{eq:ht}
 h^T_{N,\mu}=h_{N,\mu}-
 \sum_{r+s=N}\sum_{m\in\ZZ}\int_T^\infty
 F'_{r,m}(v) q^{-\Delta}w^{3Np}h^v_{r,m}h^v_{s,\mu-m}\dd v .
\end{equation}
At \(p=0\) the derivative is \(O(v^{-3/2})\).
For \(p\ne0\) the preceding bound is integrable after summation
since \(|p|\ge1/N\). Induction gives bounded functions on
\(T\ge Y\) at fixed regular parameters. The change \(\mu\mapsto\mu+N\)
is absorbed by \(m\mapsto m+r\). Apply the lower-rank identities
in \eqref{eq:time}, sum in \(b\) by \eqref{eq:splice}, and integrate
back from Lemma~\ref{lem:abel}. This proves, without dividing by
a selected theta component,
\begin{equation}\label{eq:factorT}
 S^T_{N,\mu,\lambda}=B_{N,\lambda} h^T_{N,\mu}.
\end{equation}

\subsection{The two elliptic variables}
Near \(z=0\), replace \(\bar z\) by an independent variable \(\zeta\)
and \(X\) in the recursion by \((z-\zeta)/(2i)\). We have
\begin{equation}\label{eq:complex}
 w^{3Np}e^{-2\pi v(p-3Xrs/v)^2/g}
 =e^{-4\pi v\Delta}
   \exp\left(6\pi i\zeta Np+\frac{9\pi Nrs(z-\zeta)^2}{2v}\right).
\end{equation}
We record the analytic justification of the continuation.
In \eqref{eq:ordered}, only a zero \(d_i\) gives a denominator
pole at \(z=0\). For \(d_i\ne0\) the quotient is bounded locally
uniformly, using the appropriate geometric expansion. The
positive definite quadratic form absorbs the remaining linear
exponent in \(d\). The pole order of \(H_n\) is at most \(2n-1\),
so \(z^{2N-1}S_{N,\mu,\lambda}\) is locally normally convergent
at zero, uniformly on compact \(\tau\)-sets. The same holds for
smaller ranks.

At \(z=0\) the \(B_{N,\lambda}\)'s have no common zero.
The \(\lambda\)-th Fourier coefficient in \(u\) of
\((\sum_{a\in\ZZ}q^{a^2/2}e^{2\pi i a u})^N\) is
\(q^{\lambda^2/(2N)}\eta^N B_{N,\lambda}(\tau,0)\).
The entire function being expanded is nonzero as a function of \(u\).
We may thus compute \(P\) locally using any nonvanishing component.
The cross products from \eqref{eq:blow} agree by continuation
from the convergent generating series at the cusp. Consequently
the Laurent coefficients of \(P\) are holomorphic throughout
\(\HH\). Formula~\eqref{eq:log} preserves the order bound.

In \eqref{eq:ht}, first clear poles of order at most \(2N-1\).
The two lower ranks together use at most \(2N-2\) powers of \(z\).
Equation~\eqref{eq:complex} and the Gaussian estimates give
locally normal convergence on a small bidisc by induction. Hence
the cleared functions are holomorphic in \(z,\zeta\).
On \(\zeta=0\), replace \((r,m)\) by \((s,\mu-m)\).
This changes \(p\) to \(-p\) and preserves all other factors
in the integrand after \eqref{eq:complex}, except the \(p\)-term
in the numerator of \eqref{eq:Phi}. That term cancels, leaving
\(3zrs/(2iv)\). A fixed point of the exchange has \(p=0\).
The distinction between this complex slice and real \(z\)
is essential.

\subsection{Inversion on the double lattice}
At \(T=Y\), put \(u=\tau d+hz-a\) with \(a\in\ZZ^e\).
Poisson summation in \(p\) gives the following contribution to
\(S^Y\) for a fixed composition.
\begin{equation}\label{eq:dual}
 \begin{aligned}
 &\left(\prod_j H_{n_j}\right)
 \sum_{\substack{d,a\in\ZZ^e\\P\tr d\equiv\mu+\lambda\pmod N}}
 e^{2\pi i\mu P\tr a/N}
       \frac{(-1)^e \exp E}{(2\pi i)^e\prod_i u_i},\\
 &E=\pi i\tau d\tr Gd-2\pi izL\tr d-
       \frac{\pi}{2Y}u\tr Gu+6\pi i\beta L\tr u .
 \end{aligned}
\end{equation}
For the Fourier kernel \(e^{-2\pi i a\tr p}\) the integration
in the Gaussian displacement supplies the last two terms of
\(E\). Each remaining half-line integral is \(-1/(2\pi i u_i)\).
Appendix~\ref{app:dual} proves the summation formula at general
time, including normal convergence under complex shifts.
On the physical slice one checks
\[
 \Re E=-\frac{\pi}{2Y}\bar u\tr Gu-4\pi Y\beta^2 L\tr h .
\]
Only \(d_i=a_i=0\) can give a pole near the elliptic origin.
Complexifying the last term of \(E\) adds at most linear
exponential growth in the lattice variables. After clearing poles,
\eqref{eq:factorT} and \eqref{eq:dual} agree on \(\zeta=\bar z\).
They therefore agree for independent variables by comparing the
coefficients of \(z^j\bar z^k\) on this slice.

Under \((\tau',z')=(-1/\tau,z/\tau)\), take \(d'=a,\ a'=-d\).
Then \(u'=u/\tau,\ \beta'=\tau\beta-z\), and expansion using
\eqref{eq:bridge} gives
\begin{equation}\label{eq:rotate}
 E(\tau',z';a,-d)-E(\tau,z;d,a)=
 -2\pi i d\tr Ga-\frac{4\pi iz^2}{\tau} L\tr h .
\end{equation}
Modulo one, \(d\tr Ga\equiv-(P\tr d)(P\tr a)/N\).
The transformed restriction is \(P\tr a\equiv\mu'+\lambda'\).
The cross term in \eqref{eq:rotate} combines with the transformed
character to give \(e^{2\pi i\lambda'P\tr d/N}\).
Equivalently the original array is transformed by
\(N^{-1}e^{2\pi i(\lambda\lambda'-\mu\mu')/N}\), summed over
\(\mu,\lambda\bmod N\). Indeed, inserting
\(\lambda\equiv P\tr d-\mu\) in this finite sum leaves a single
complete character sum over \(\mu\). No division by a prefix
rank is involved.

Let \(J_n=4(2n^3+n)/3\). Jacobi and eta inversion
\cite{DLMF} give the multiplier
\((-1)^n\tau^{-1} e^{-\pi iJ_nz^2/\tau}\) on \(H_n\).
The reciprocals of the \(u_i\)'s give \(\tau^e\) together.
Summing the trapezoidal errors of \(x(N-x)\) over the intervals
of lengths \(n_j\) gives \(L\tr h=2(N^3-\sum_jn_j^3)/3\).
Thus \(\sum_j J_{n_j}+4L\tr h=J_N\) for every composition.
Poisson summation on \eqref{eq:exc} gives
\begin{equation}\label{eq:Bmod}
 B_{N,\lambda'}(-1/\tau,z/\tau)=
 \frac{(-i\tau)^{-1/2}}{\sqrt N}
 e^{\pi i N(N^2-1)z^2/(3\tau)}
 \sum_{\lambda\bmod N}e^{2\pi i\lambda\lambda'/N}B_{N,\lambda}(\tau,z).
\end{equation}
Here the zero-sum lattice \(A_{N-1}\) has determinant \(N\).
The centered cosets pair to \(-\lambda\lambda'/N\) modulo one,
and the elliptic vector has squared length \(N(N^2-1)/3\).

Define
\[
 W_{N,\mu}=(w-w^{-1})\eta^{3N}h_{N,\mu},\quad
 W^T_{N,\mu}=(w-w^{-1})\eta^{3N}h^T_{N,\mu}\big|_{\zeta=0},
 \qquad \widehat W=W^Y .
\]
Write \(k_N=3(N-1)/2\) and
\((\cF_N)_{\mu,\nu}=N^{-1/2}e^{-2\pi i\mu\nu/N}\).
The slice \(\zeta=0\) is preserved by inversion.
Cancel the exceptional vector using \eqref{eq:Bmod} and its
nonvanishing. Combining eta and sine factors yields
\begin{equation}\label{eq:Wmod}
 \begin{aligned}
 \widehat W_N(-1/\tau,z/\tau)
 &=(-1)^{N+1}(-i\tau)^{k_N}
 \frac{\tau\sin(2\pi z/\tau)}{\sin(2\pi z)}\\
 &\quad{}\times e^{-\pi i(3N^3+N)z^2/\tau}
                   \cF_N\widehat W_N(\tau,z).
 \end{aligned}
\end{equation}

\subsection{The polar obstruction}
\begin{lem}\label{lem:poles}
In ranks \(1\le N\le4\), \(W_N\) and \(W_N^T\) are holomorphic at
\(z=0\). For \(T\ge Y\) the latter assertion holds with locally
uniform bounds.
\end{lem}

\begin{proof}
Rank one follows from the simple zero of the odd theta function.
Assume the assertion in smaller ranks. After the cancellation in
\eqref{eq:complex}, the factor \(z\) from the numerator of
\eqref{eq:Phi} and the external \(w-w^{-1}\) absorb the two
possible simple poles of the lower \(h^v\)'s. The resulting
integrals converge locally uniformly for \(T\ge Y\).
Thus \(W_N^T-W_N\) is holomorphic at zero.

Suppose the highest pole order is \(j\ge1\), and denote the
coefficient of \(z^{-j}\) by the vector \(f(\tau)\).
Its entries are holomorphic on \(\HH\), and it is the same for
\(W_N\) and \(\widehat W_N\). Comparing Laurent coefficients in
\eqref{eq:Wmod}, \(f\) transforms under inversion with weight
\(k_N-j\) and a constant unitary matrix. Under translation it also
has a constant unitary multiplier. In fact, set \(\lambda=0\).
The two exponents \(d\tr Gd/2\) and \(d\tr p\) are congruent
modulo one to \(\mu/2-\mu^2/(2N)\) and \(\mu^2/N\), respectively.
The eta powers in \(W_N\), \(B_{N,0}\), and the vertex factors
cancel the remaining shifts, giving the phase
\(\exp(-\pi i(N-1)\mu^2/N)\). The products in
\eqref{eq:log} preserve it since \(M_a/r_a=\mu/N\) and
\(\mu^2-\sum M_a^2\) is even.

Represent \(0\le\mu<N\). For small positive \(\beta\) the chamber
expansion has \(d_i p_i\ge0\) in every nonzero term. The normalized
vertices \(\eta^{4n}H_n\) have only nonnegative integral
\(q\)-powers. The factor \(\eta^N B_{N,0}\) has constant term one.
For \(\mu\ne0\), integrality of the \(k_j\)'s gives
\begin{equation}\label{eq:cuspbound}
 \frac12d\tr Gd=\frac12\left(\sum_jn_jk_j^2-\mu^2/N\right)
 \ge\frac{\mu(N-\mu)}{2N}\ge\frac{N-1}{2N}.
\end{equation}
The first lower bound adds exactly in a fixed-slope split.
On a small fixed circle in \(z\), keep the rational denominator
when \(d_i=0\) and expand according to the sign of \(d_i\) otherwise.
For large \(Y\) this is uniform on the circle, so the bound passes
to the Laurent coefficients. For \(\mu=0\) the only remaining
obstruction is the constant term.

Put \(t=w^2\), \(p_n=[q^0]\eta^{3n}P_{n,0}\). In the constant
term every \(k_j=0\). The product formula for \(\vartheta_1\) gives
\begin{equation}\label{eq:constant}
 \begin{aligned}
 a_n&=[q^0]\eta^{4n}H_n
 =\frac{-w^{n^2}}{(1-t^n)\prod_{j<n}(1-t^j)^2},\\
 p_N&=\sum_{\mathbf n}
       \frac{\prod_j a_{n_j}}{\prod_{i<s}(1-t^{n_i+n_{i+1}})}
   =\frac{(-w)^N}{\prod_{j=1}^N(1-t^j)}\qquad(1\le N\le4).
 \end{aligned}
\end{equation}
For the last equality, divide the finite sum by \(w^N\) and
multiply by \(\prod_{j=1}^N(1-t^j)^{N+1-j}\).
The respective numerators from the \(1,2,4,8\) compositions are
\[
 -1,\quad 1-t,\quad -(1-t)^2(1-t^2),\quad
             (1-t)^3(1-t^2)^2(1-t^3).
\]
Thus \(P(u)=1+\sum_{n=1}^4p_nu^n\) satisfies
\(P(tu)\equiv(1+wu)P(u)\pmod {u^5}\). Taking logarithms gives
\([q^0]\eta^{3N}h_{N,0}=(-w)^N/[N(1-t^N)]\). Multiplication
by \(w-w^{-1}\) gives a regular function with value
\((-1)^{N+1}/N^2\). Hence \(f\) vanishes at least to the order
on the right of \eqref{eq:cuspbound}.

For \(N=2,3,4\) one has \((N-1)/(2N)>(k_N-j)/12\).
The holomorphic vector \(f/\eta^{2(k_N-j)}\) has invariant norm
and tends to zero at the cusp. A positive maximum on a standard
fundamental domain would be a global maximum in \(\HH\).
Taking its inner product with the unit vector in the maximizing
direction contradicts the scalar maximum principle and the
cusp limit. This excludes the putative pole.
\end{proof}

\subsection{Unrefined recursion}
Let \(V^T=W^T|_{z=0}\) and \(\widehat V=V^Y\).
By \eqref{eq:ht} and \eqref{eq:complex}, the signed numerator
\(-3zrs/(2iv)\), divided by \(w-w^{-1}\sim4\pi iz\),
gives \(3rs/(8\pi v)\). Consequently
\begin{equation}\label{eq:realrec}
 V^T_{N,\mu}=V_{N,\mu}+
 \sum_{r+s=N}\frac{3\sqrt{Nrs}}{8\pi\sqrt2}
 \sum_{m\in\ZZ}q^{-\Delta}\int_T^\infty
 e^{-4\pi v\Delta} V^v_{r,m}V^v_{s,\mu-m}\frac{\dd v}{v^{3/2}} .
\end{equation}
In particular the sign is positive. By \eqref{eq:Wmod} and the
translation computation,
\begin{equation}\label{eq:law}
 \begin{aligned}
 \widehat V_N(-1/\tau)&=(-1)^{N+1}(-i\tau)^{k_N}\cF_N\widehat V_N(\tau),\\
 \widehat V_{N,\mu}(\tau+1)&=e^{-\pi i(N-1)\mu^2/N}\widehat V_{N,\mu}(\tau).
 \end{aligned}
\end{equation}
In the second line the difference between the two child exponents
minus \(\Delta\) and the predicted parent exponent is the integer
\(m(\mu-m)\). Powers on the right half-plane use the branch
positive on the positive axis.

For the \(3+1\) and \(2+2\) splits of four, writing
\(\ell=\mu/4-m/r\), formula~\eqref{eq:gap} gives
\(\Delta=6\ell^2\) and \(2\ell^2\), respectively. The first
value follows from the quadratic splitting before the Gaussian
integration. Appendix~\ref{app:normal} records a convention check.

\section{A common cusp and the two trees of depth three}\label{sec:cusp}
\subsection{Recovering the holomorphic series}
Introduce an independent variable \(\sigma\in\HH\). Starting with
\(\cV_{1,0}=1\), put \(A_{N,r}=3\sqrt{Nrs}/(8\pi)\) for \(s=N-r\),
and set
\begin{equation}\label{eq:primitive}
 \begin{aligned}
 \cV_{N,\mu}(\tau,\sigma)
 &=V_{N,\mu}(\tau)+\sum_{r+s=N} A_{N,r}\sum_{m\in\ZZ}
 \int_\sigma^{i\infty}
 \frac{e^{2\pi i\Delta t}}{[-i(\tau+t)]^{3/2}}\\[-2pt]
 &\hspace{30mm}{}\times \cV_{r,m}(\tau,t)
                 \cV_{s,\mu-m}(\tau,t)\frac{\dd t}{i}.
 \end{aligned}
\end{equation}

\begin{lem}\label{lem:primitive}
These functions are holomorphic on \(\HH^2\), restrict to
\(\widehat V\) at \(\sigma=-\bar\tau\), and satisfy
\eqref{eq:law} with the second argument transformed to
\(-1/\sigma\) and \(\sigma-1\), respectively.
\end{lem}
\begin{proof}
Group \(m\) by the two residual child fluxes. Each resulting
unary theta sum is bounded absolutely by \(C(1+y^{-1/2})\)
at \(\Im t=y>0\), by comparison with a Gaussian integral.
On compact \(\tau\)-sets the denominator gives a factor
\(O((1+y)^{-3/2})\). Induction therefore gives a uniform bound
for the lower-rank functions in the entire second half-plane
by integration on vertical lines. It also proves local normal
convergence, integrability at the real boundary and convergence
to \(V\) as \(\Im\sigma\to\infty\). The integrands are holomorphic
and horizontal connecting integrals of bounded length at height
\(y\) tend to zero as \(y\to\infty\). This defines holomorphic
primitives.

On \(\sigma=-\tau+2iT\), substitute \(t=-\tau+2iv\).
Then \(\dd t/i=2\dd v\), the denominator is \((2v)^{3/2}\),
and the numerator is \(q^{-\Delta}e^{-4\pi v\Delta}\).
Induction recovers \eqref{eq:realrec}, with \(T=Y\) giving
the stated restriction. The differences of the two proposed
transformation laws are holomorphic and vanish on this slice
by \eqref{eq:law}. In local coordinates \((\xi,-\bar\xi)\)
on the slice, uniqueness of the power series in \(\xi,\bar\xi\)
annuls every Taylor coefficient. This proves the identities on
\(\HH^2\).
\end{proof}

Two inversions send a flux to its negative since
\(\cF_N^2\) is the corresponding permutation. The weight factors
cancel. Taking the limit at infinity in the second variable
gives \(V_{N,\mu}=V_{N,-\mu}\). All translation phases in the
four ranks have order dividing 24. Applying inversion, translation
by \(-c\), and inversion for \(c\in24\ZZ_{>0}\) gives
\begin{equation}\label{eq:parabolic}
 \cV_{N,\mu}\left(\frac{\tau}{1+c\tau},
                       \frac{\sigma}{1-c\sigma}\right)
 =(1+c\tau)^{k_N}\cV_{N,\mu}(\tau,\sigma).
\end{equation}
Both inversion bases lie in the right half-plane. The sum of
their arguments lies in \((-\pi,\pi)\), fixing the power of
\(1+c\tau\). As \(\sigma\to i\infty\) on the imaginary axis the
transformed point approaches \(-1/c\). Its horizontal distance
from the vertical line through \(-1/c\) is \(O(y^2)\) at
height \(y\). The theta bound above makes the integral of the
connecting segment \(O(y^{3/2})\). Thus the vertical boundary
value may be used.

Fix a putative polynomial relation. Only finitely many scales
\(u\) occur, including those in its coefficients. Take a positive
integer \(M\) such that \(M/u\in24\ZZ_{>0}\) for all of them.
The substitution \(c=M/u\) in \eqref{eq:parabolic} gives
\begin{equation}\label{eq:path}
 \begin{gathered}
 x>0,\qquad Z=1+x,\qquad \tau=-1/M+i/(M^2x),\qquad
 J=i/(Mx),\qquad D=\frac{M^2x^2}{2\pi}\partial_Z,\\
 V_{N,\mu}(u\tau)
 =J^{-k_N}\cV_{N,\mu}(u/M+iux,-u/M).
 \end{gathered}
\end{equation}
Indeed \(1+M\tau=J\) and \(u\tau/J=u/M+iux\).
This is an identity of actual functions along one common path.

\subsection{Short intervals and zero frequencies}
Expand \eqref{eq:primitive} recursively, setting
\(t=-u/M+iuy\) at every vertex. Along every branch the variables
increase away from the root. Each vertex gives
\[
 u^{-1/2}e^{-ay-ia/M}(x+y)^{-3/2}\dd y,\qquad a=2\pi u\Delta .
\]
Incomparable variables may be ordered by partitioning the product
of the two integration regions. The common faces have measure zero.
All orders have positive sign.

At each vertex fix the residues of the two children. Adding \(Nl\)
to the parent flux and \(rl\) to its left integer \(m\) adds
\(sl\) to its right integer, preserving all residues and \(\Delta\).
Thus representatives can be chosen independently from the top
down. For fixed residues each splitting integer ranges over its
own arithmetic progression. This proves that the preceding bounds
for the unary theta sums may be multiplied.

Let \(L\) now denote a common multiple of the denominators of all
scales. Set
\begin{equation}\label{eq:E}
 \lambda_0=2\pi/24,\qquad \delta=\lambda_0/L,\qquad E=e^{-\delta x}.
\end{equation}
By \eqref{eq:gap}, \(a\in\delta\ZZ_{\ge0}\). Fourier exponents
of all the undilated leaves have denominators dividing 24,
by the translation phases. Thus unsplit leaves at \(u/M+iux\)
have convergent power series in \(E\). For \(\eta\), two
inversions and the intervening translation give the same conclusion
up to \(J^{-1/2}\). For \(\Theta\) the lattice with Gram matrix
\(\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)\)
has discriminant group of order three. Poisson summation gives
the finite Fourier transform on its three theta components under
inversion, with factor \(-i\tau\). Their quadratic residues are
\(0,1/3,1/3\). Translation by a multiple of three acts trivially
and the square of the Fourier transform fixes the zero class.
This gives the factor \(J^{-1}\) on return. The function \(q\)
itself is analytic in \(1/x\) at zero.

Split each totally ordered integral at \(y=1\).
The short variables form an initial segment, leaving a product
of two regions. On the first region the integrable theta bounds
and the uniformly converging binomial series for
\((x+y)^{-3/2}\) give a convergent Laurent series in \(Z^{-1/2}\).
On the long region put \(y=1+t\). Each letter then carries the
factor \(e^{-(1+i/M)a}\). If \(a=0\), integrate between the two
adjacent endpoints using \((Z+t)^{1-k}/(1-k)\), where \(k>1\)
is the current power in the denominator. The endpoint at infinity
vanishes. A finite endpoint contributes a power of \(Z\) or
increases a neighboring power by \(k-1\). Each such step removes
one integration.

\subsection{The top terms}
For a word \(W=((a_1,k_1),\ldots,(a_n,k_n))\), put
\(\abs W=\sum a_j,\ \kappa(W)=\sum k_j\), where
\(a_j\in\delta\ZZ_{>0}\), \(k_j\in\frac12\ZZ_{>0}\). Write
\begin{equation}\label{eq:word}
 I_W(Z)=\int_{0<t_1<\cdots<t_n}
 \prod_{j=1}^n e^{-a_jt_j}(Z+t_j)^{-k_j}
       \dd t_1\cdots\dd t_n,\qquad I_{\varnothing}=1 .
\end{equation}
Let \(\cA\) be the field of convergent Laurent series in \(Z^{-1/2}\)
at zero in that variable. For fixed length \(n\le l\) and a fixed
list of powers allow sums \(\sum_W\omega(W)I_W\) with
\(\abs{\omega(W)}\le C e^{-\epsilon\abs W}\) for some
\(\epsilon>0\). Write \(\cI_l\) for the ring of analytic germs at
positive real infinity generated by these sums over \(\cA\),
and \(\cI=\cI_3\). Let \(\cR_l\) be the ring generated by
\(\cI_l\) and the convergent Laurent series in \(E\). Laurent
principal parts are finite. All ring operations are finite.

When the powers are all \(3/2\), use the notation \(I_{a,b,c}\).
Define two multisets by the following integer parametrizations,
omitting triples with any zero coordinate.
\begin{equation}\label{eq:trees}
 \begin{aligned}
 \cA_\mu:\ &\big((4m-3\mu)^2,\,2(3n-2m)^2,\,6k^2\big),
       && k\equiv n\pmod2,\\
 \cB_\mu:\ &\big(3(2m-\mu)^2,\,6j^2,\,6k^2\big),
       && j\equiv m,\ k\equiv\mu-m\pmod2 .
 \end{aligned}
\end{equation}
For each choice in \(\cB_\mu\) include the order interchanging
the last two entries as well, even if they coincide. Put
\begin{equation}\label{eq:top}
 \begin{aligned}
 T_{a,b,c}&=e^{-(1+i/M)(a+b+c)}I_{a,b,c},\\
 Y_{d,\mu}
 &=\frac{81}{32\pi^3}\sum_{(a,b,c)\in\lambda_0d\,\cA_\mu}T_{a,b,c}
 +\frac{27}{64\pi^3}\sum_{(a,b,c)\in\lambda_0d\,\cB_\mu}T_{a,b,c}.
 \end{aligned}
\end{equation}

\begin{lem}\label{lem:top}
Each \(Y_{d,\mu}\) belongs to \(\cI\). The generators of
\eqref{eq:field} along \eqref{eq:path} belong to \(\cR_2\) for the
chosen scales, and
\begin{equation}\label{eq:lower}
 d^{3/2}J^{9/2} V_{4,\mu}(d\tau)-Y_{d,\mu}(Z)\in\cR_2.
\end{equation}
\end{lem}
\begin{proof}
Each split adds one leaf and each leaf has positive rank.
Thus depth is at most \(N-1\). At rank four only full splitting
into four constant leaves can attain depth three. Any short
variable or zero frequency reduces this to at most two.
For fixed frequencies the number of integer choices is bounded
polynomially, directly from the quadratic formulas at each
vertex. The long-interval weights absorb this growth.

In a \(3+1\) split followed by \(2+1\), record the integers of
the larger children as \(m,n\), and write \(k=2l-n\) at the
last split. Formula~\eqref{eq:gap} gives the first line of
\eqref{eq:trees}. Interchanging the two children at either of
the first two vertices gives the coefficient
\((2A_{4,3})(2A_{3,2})A_{2,1}=81/(32\pi^3)\).
In a \(2+2\) split the two integers are \(m,\mu-m\), giving
the second line. The factor is \(A_{4,2}A_{2,1}^2=27/(64\pi^3)\).
The two orders of the children are already in the multiset.
The three changes of variable give \(d^{-3/2}\).
This proves \eqref{eq:lower}.
\end{proof}

\section{A jump that respects analytic relations}\label{sec:jump}
\subsection{Uniqueness from powers at infinity}
For a nonempty word let \(W'\) denote the word obtained by deleting
the first letter. Integrate by parts in the direction that translates
all times together. This direction is tangent to the internal
diagonals. Only \(t_1=0\) contributes a boundary term, since the
integrand decays at infinity. It follows that
\begin{equation}\label{eq:diffword}
 (\partial_Z-\abs W)I_W=-Z^{-k_1}I_{W'} .
\end{equation}
A polynomial in the frequencies can be absorbed by reducing the
exponential decay exponent. Summing over the deleted first
frequency also preserves exponential decay. Thus \(\cI_l\)
is a differential domain, as is \(\cR_l\) since
\(\partial_Z E=-\delta E\).

\begin{lem}\label{lem:unique}
A nonzero element of \(\cI\) has a first nonzero asymptotic
power both on the positive axis and on the negative axis after
upper continuation. Its full expansion in half-integral powers
on the positive axis determines the germ uniquely.
\end{lem}
\begin{proof}
First consider the positive axis. Represent each denominator in
\eqref{eq:word} by a gamma integral and set the gamma variables
equal to \(s u_j\), \(\sum_j u_j=1\). Replace the ordered times by
successive nonnegative differences. The resulting integrals over
these differences separate. With \(A_i=\sum_{j\ge i}a_j\),
\(\kappa=\kappa(W)\) and \(\Sigma\) the standard simplex, this gives
\begin{equation}\label{eq:density}
 \begin{aligned}
 I_W(Z)&=\int_0^\infty e^{-Zs}s^{\kappa-1}H_W(s)\dd s,\\
 H_W(s)&=\int_\Sigma
 \frac{\prod_j [u_j^{k_j-1}/\Gamma(k_j)]}
      {\prod_{i=1}^n (A_i+s\sum_{j=i}^n u_j)}\dd u .
 \end{aligned}
\end{equation}
Here \(\dd u\) uses the first \(n-1\) coordinates and the
one-letter simplex has mass one. Positivity justifies the first
interchange at real positive \(Z\). For \(\Re s>-\delta/2\)
each denominator factor has real part at least \(\delta/2\).
Thus \(H_W\) is holomorphic there, uniformly bounded by
\((2/\delta)^n/\Gamma(\kappa)\). The same holomorphy holds
for every allowed weighted sum.

Multiplication of Laplace transforms convolves their densities.
After extracting the power \(s^{\alpha+\beta-1}\), the
convolution of densities \(s^{\alpha-1}H_1(s)\) and
\(s^{\beta-1}H_2(s)\), \(\alpha,\beta>0\), has factor
\[
 \int_0^1 t^{\alpha-1}(1-t)^{\beta-1}
             H_1(ts)H_2((1-t)s)\dd t .
\]
It is holomorphic in the same half-plane and preserves at most
exponential growth on the positive ray. The product formula holds
for all sufficiently large positive \(Z\) by absolute convergence.

Distribute any finite expression into a finite sum of products,
combining its convergent coefficients term by term. Multiply by
a common \(Z^{-m}\) so each such coefficient has only strictly
positive powers of \(Z^{-1/2}\). Separating the two parities,
each part has the form \(Z^{-\beta}\sum_{j\ge0}b_jZ^{-j}\),
\(\beta\in\frac12\ZZ_{>0}\), with density
\[
 s^{\beta-1}\sum_{j\ge0}\frac{b_js^j}{\Gamma(\beta+j)} .
\]
The series here is entire of at most exponential growth since
the \(b_j\)'s are geometrically bounded. Combining the finitely
many densities by parity and extracting the least power in each
class leaves two holomorphic factors on \(\Re s>-\delta/2\).
Split the Laplace integral at a small fixed positive number.
The tail is exponentially small. Taylor expansion with remainder
on the first interval carries each density coefficient to the
corresponding asymptotic coefficient times a nonzero gamma value.
If every asymptotic coefficient vanishes, both factors vanish near
zero and hence along the whole positive ray. The germ is zero.

For the continuation rotate all times onto the same ray of
argument \(\phi\), using \(0,\pi/3,-\pi/3\). One can first fix
\(t_j/t_n\) for \(j<n\) and rotate only \(t_n\), with the
corresponding Jacobian. For positive \(Z\) no pole or cut is
crossed, and the large circular arc tends to zero by exponential
decay. Continue \(Z\) into the resulting sectors, following the
powers continuously. For \(\abs{\arg Z-\phi}\le 2\pi/3\) and
\(0\le\lambda\le1\),
\[
 \abs{Z+\lambda t_j}\ge\tfrac12(\abs Z+\lambda\abs{t_j}),
 \qquad
 \left|\prod_j e^{-a_jt_j}\right|
   \le\exp\left(-\tfrac{\delta}{2}\sum_j\abs{t_j}\right).
\]
Extract the powers of \(Z\) and Taylor expand
\(\prod_j(1+\lambda t_j/Z)^{-k_j}\) at zero in \(\lambda\).
At \(\lambda=1\) the remainder after Taylor expansion through
degree \(m-1\) is bounded by \(C_m(\sum\abs{t_j}/\abs Z)^m\).
The bound is integrable against the displayed exponential,
uniformly in the frequencies. The coefficients are exponential
moments whose rays can be rotated back. Hence the only change
in the expansion on either side is the branch of the half-integral
powers. The conclusion passes to weighted sums, finite products
and convergent coefficients. If all coefficients on the upper
negative ray vanished, all would vanish on the positive ray,
which proves the claim.
\end{proof}

\subsection{Aligned continuations and suffix constants}
Denote upper and lower continuations to the negative axis by
\(+\) and \(-\). On the lower side multiply the value of \(I_W\)
by \(\chi(W)=(-1)^{2\kappa(W)}\), and replace \(Z^{-1/2}\)
by its negative in convergent coefficients. Use a tilde for the
result. This operation preserves zero relations. Indeed, each
weighted generator has a fixed power class modulo one. Split
each convergent coefficient into its two classes, distribute the
finite products, and group terms by their total class. The two
expansions have disjoint supports. For a zero germ each group is
therefore zero by Lemma~\ref{lem:unique}. Negating the half-odd
group and continuing downwards preserves zero. On \(\cA\) the
result agrees with upper continuation.

\begin{lem}\label{lem:suffix}
There is a constant \(C_V\) for each nonempty suffix \(V\) such
that
\begin{equation}\label{eq:jump}
 \widetilde I_W^- - I_W^+
   =\sum_{\substack{W=UV\\V\ne\varnothing}} C_V e^{\abs V Z}I_U^+ .
\end{equation}
The prefix may be empty. With fixed powers and spacing \(\delta\)
one has \(\abs{C_V}e^{-\abs V}\le C\) uniformly in the frequencies.
For one letter of power \(3/2\),
\begin{equation}\label{eq:ca}
 c_a=C_{(a,3/2)}=4\sqrt{\pi a}.
\end{equation}
\end{lem}
\begin{proof}
Denote the left side of \eqref{eq:jump} by \(B_W\).
As \(\chi(W)=(-1)^{2k_1}\chi(W')\), \eqref{eq:diffword} gives
\[
 (\partial_Z-\abs W)B_W=-Z_+^{-k_1}B_{W'} .
\]
For each nonempty prefix \(U\),
\[
 (\partial_Z-\abs W)(e^{\abs V Z}I_U^+)
 =-Z_+^{-k_1}e^{\abs V Z}I_{U'}^+ .
\]
The suffixes here are precisely the nonempty suffixes of \(W'\).
Induction leaves a solution of the homogeneous equation,
\(C_W e^{\abs W Z}\), which is the term with empty prefix.
Evaluation at \(Z=-1\) gives the bound inductively, since the
rotated integrals are bounded there uniformly in the frequencies.

For a single letter of power \(1/2\) both unaligned limits at the
origin equal \(\sqrt{\pi/a}\). This follows by dominated convergence
on the rotated rays with majorant \(C t^{-1/2}e^{-at/2}\) in
radial coordinates. The alignment changes the lower sign, giving
constant \(-2\sqrt{\pi/a}\). Integration by parts gives
\(I_{(a,3/2)}=2Z^{-1/2}-2aI_{(a,1/2)}\).
The first term cancels on alignment, proving \eqref{eq:ca}.
\end{proof}

\subsection{Separating the jump parameter}
\begin{prop}\label{prop:jump}
There is an \(\cA\)-algebra homomorphism
\(S_v:\cI\longrightarrow\cI[[v]]\) acting term by term on
the allowed weighted sums by
\begin{equation}\label{eq:Sv}
 S_v I_W=I_W+
 \sum_{\substack{W=UV\\V\ne\varnothing}}
          C_V v^{\abs V/\delta} I_U .
\end{equation}
\end{prop}
\begin{proof}
First substitute in a finite expression in the generators,
obtaining \(\sum_{n\ge0}B_nv^n\). In a single generator a
coefficient of positive degree \(n\) fixes the suffix sum
at \(\delta n\). There are at most \(C(1+n)^2\) frequency
lists for this suffix since its length is at most three.
The prefix still has an exponentially decaying weight.
Thus every coefficient lies in \(\cI\).

Suppose the input expression represents the zero germ.
For \(Z=-X\) with \(X\) sufficiently large, the bound of
Lemma~\ref{lem:suffix} and the rotated prefix integral estimates
give constants \(C,p,q_0\) independent of \(n,X\) such that
\begin{equation}\label{eq:jumpbound}
 \abs{B_n^+(-X)}\le C(1+n)^p e^{\delta n}(1+X)^{q_0}.
\end{equation}
Indeed the sum of absolute prefix weights is bounded, and the
suffix count introduces only a polynomial in \(n\). Convergent
Laurent coefficients are polynomially bounded in \(X\).
Finite products convolve the degrees, introducing only a further
polynomial factor.

At \(v=e^{-\delta X}\) the series is absolutely convergent.
By \eqref{eq:jump} its sum is exactly the aligned lower value
of the input, hence zero. If \(B_m\) is the first nonzero
coefficient, divide by \(v^m\) and apply \eqref{eq:jumpbound}
to the remaining geometric tail. This gives
\[
 \abs{B_m^+(-X)}\le C_m(1+X)^{q_0}e^{-\delta X}
\]
for all large \(X\), contradicting Lemma~\ref{lem:unique}.
Thus every coefficient vanishes. Applying this to the difference
of two presentations proves independence of the presentation.
Multiplicativity and additivity now descend from the substitutions.
\end{proof}

The restriction to \(\cI\) in Proposition~\ref{prop:jump}
matters, as in the two-letter setting \cite[Section 6]{HelThree}.
Under the actual substitution \(v=e^{\delta Z}\) the relation
\(vE=e^\delta\) holds identically. The coefficients of the
formal polynomial \(vE-e^\delta\) would therefore escape detection
if \(E\) were included in the same argument. Section~\ref{sec:return}
treats \(E\) separately on the positive axis.

\section{Triple brackets and arithmetic multiplicities}\label{sec:rank}
\subsection{Products of smaller depth}
Use three independent formal variables \(u,v,w\), with \(w\)
here denoting the third formal variable. Extend the substitutions
coefficientwise to \(\cI[[u,v,w]]\), fixing all three variables.
Each total degree uses finitely many terms. Put \(N_v=S_v-1\).
This operator raises the filtration by total degree by at least
one. Define
\begin{equation}\label{eq:bracket}
 \begin{aligned}
 S_v^t&=\sum_{j\ge0}\binom tj N_v^j,\qquad
 L_v=\log S_v=\sum_{j\ge1}\frac{(-1)^{j-1}}j N_v^j,\\
 \cL&=[L_u,[L_v,L_w]],\qquad [A,B]=AB-BA .
 \end{aligned}
\end{equation}

\begin{prop}\label{prop:bracket}
The operator \(\cL\) is a derivation annihilating every element
of \(\cI_2\). For \(F=\sum\omega(a,b,c)I_{a,b,c}\) with the
allowed decay and all powers equal to \(3/2\),
\begin{equation}\label{eq:trace}
 \begin{aligned}
 &[u^{a/\delta}v^{b/\delta}w^{c/\delta}]\cL(F)\\
 &\quad=c_ac_bc_c\{\omega(a,b,c)-\omega(a,c,b)
                  -\omega(b,c,a)+\omega(c,b,a)\}.
 \end{aligned}
\end{equation}
\end{prop}
\begin{proof}
At each finite truncation in total degree, \(S_v^t\) is polynomial
in \(t\). For a nonnegative integer \(t\) it is the \(t\)-fold
iterate of \(S_v\), so preserves products. For two fixed inputs
the difference of the two sides of multiplicativity is a
vector-valued polynomial vanishing at every nonnegative integer.
Interpolation gives the identity at all \(t\). Differentiation at
zero, using \(\left.\partial_t\binom tj\right|_{t=0}=(-1)^{j-1}/j\)
for \(j\ge1\), gives the Leibniz rule for \(L_v\).
Commutators of derivations are derivations.

Each occurrence of \(N\) on a single weighted generator removes
at least one final letter. At each fixed degree the remaining
prefix sums still have the prescribed exponential decay.
Consequently three such operations kill every generator of
length at most two. The Leibniz rule then kills all their products.
On a length-three sum any four deletions vanish. Hence \(\cL\)
on this subspace equals
\[
 N_uN_vN_w-N_uN_wN_v-N_vN_wN_u+N_wN_vN_u .
\]
Each operator must remove exactly one letter. Reading right to
left gives the four original orders \(abc,acb,bca,cba\).
This proves \eqref{eq:trace}, including resonances such as
\(a+b=c\). No two-letter suffix can occur in three successive
nonempty deletions of a three-letter word.
\end{proof}

Denote the coefficient on the left of \eqref{eq:trace}, as an
operator on \(\cI\), by \(\partial_{a,b,c}\). Since the inputs
have no formal parameters, coefficient extraction in the Leibniz
rule gives an ordinary derivation \(\cI\to\cI\). It extends
uniquely by the quotient rule to \(\Frac(\cI)\) and vanishes on
\(F_2=\Frac(\cI_2)\). In \eqref{eq:diffword} the length-three part
of the derivative multiplies each word by its total frequency.
After a first deletion every subsequent derivative stays in
\(\cI_2\). The four permutations have the same total frequency,
so
\begin{equation}\label{eq:jets}
 \partial_{a,b,c}(\partial_Z^k F)
       =(a+b+c)^k\partial_{a,b,c}(F).
\end{equation}
For clarity, the substitution itself satisfies
\(S_v(\partial_Z f)=(\partial_Z+\delta v\partial_v)S_v(f)\).
In \eqref{eq:Sv} the Euler operator supplies the suffix frequency,
and \eqref{eq:diffword} applied to the prefix supplies the rest.

\subsection{The multiplicity across scales}
For a row indexed by \(d\in S,\ \mu\in\{0,1,2\},\ 0\le j\le R\),
choose
\begin{equation}\label{eq:rows}
 A=12j+4-3\mu,\quad
 (a,b,c)=\lambda_0 d(A^2,2,6),\quad
 \rho_{d,\mu,j}=\lambda_0 d(A^2+8).
\end{equation}
Write \([t]_4\) for reduction modulo four up to sign with values
in \(\{0,1,2\}\), and let \((m_0,m_1,m_2)=(4,2,4)\).

\begin{lem}\label{lem:count}
For the row \eqref{eq:rows} applied to the column \(Y_{e,\nu}\),
only the original order of the first tree in \eqref{eq:trees}
contributes to \eqref{eq:trace}. Its multiplicity is
\begin{equation}\label{eq:C}
 C_{d\mu,e\nu}=
 \begin{cases}
 m_\nu(1+\ind_{3\mid h})\ind_{\nu=[h\mu]_4},
    &d=eh^2,\quad h\in\ZZ_{>0},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Divide by \(\lambda_0 d\). In positive rationals modulo squares
the three target classes are \(1,2,6\), all distinct. The second
tree has two entries of the same class, excluding all orders.
For the first tree multiplication by the class of \(e/d\) must
preserve \(\{1,2,6\}\). A nonidentity class acts by a fixed-point-free
involution, impossible on a set of odd size. Thus \(e/d\) is a
square and the three distinct classes force the original order.

The second entry gives \(d=e(3n-2m)^2\).
With \(h=\abs{3n-2m}\) the equations become
\[
 4m-3\nu=\epsilon hA,\qquad
 3n-2m=\epsilon' h,\qquad k=\pm h,
 \qquad \epsilon,\epsilon'\in\{1,-1\}.
\]
The first congruence is \(\nu\equiv\epsilon h\mu\bmod 4\).
When solvable it admits respectively \(2,1,2\) choices of
\(\epsilon\) according to \(\nu=0,1,2\).
Also \(A\equiv1\bmod3\), so \(m\equiv\epsilon h\bmod3\).
For integral \(n\) we require \((2\epsilon+\epsilon')h\equiv0\bmod3\).
If \(3\nmid h\) this forces \(\epsilon'=\epsilon\), and otherwise
either sign works. Finally \(n\equiv h\bmod2\), so both signs of
\(k\) work. The count is independent of \(j\).
\end{proof}

For example the column \(e=1,\nu=0\) contributes four times
to \(d=4,\mu=0\) and eight times to \(d=9,\mu=0\).
Keeping these contributions is necessary for the full matrix.

\subsection{All finite derivative orders}
Let \(\mathbf X=(\partial_Z^kY_{e,\nu})_{e,\nu,k}\), with
\(0\le k\le R\). Apply the row derivations to its entries.
Equations \eqref{eq:top}, \eqref{eq:trace}, \eqref{eq:jets} and
\eqref{eq:C} give the common nonzero factor in each row
\begin{equation}\label{eq:B}
 B_{d,\mu,j}=\frac{81}{32\pi^3}c_a c_b c_c
                     e^{-(1+i/M)\rho_{d,\mu,j}}.
\end{equation}
After dividing by these factors, the entry is
\(\rho_{d,\mu,j}^{\,k} C_{d\mu,e\nu}\).
Ordering the scales increasingly, the resulting matrix is
\begin{equation}\label{eq:matrix}
 \diag_{(d,\mu)}
 \left[\big(\rho_{d,\mu,j}^{\,k}\big)_{0\le j,k\le R}\right]
               (C\otimes I_{R+1}).
\end{equation}
The matrix \(C\) is block lower triangular with diagonal blocks
\(\diag(4,2,4)\). For \(j>i\ge0\),
\[
 \rho_{d,\mu,j}-\rho_{d,\mu,i}
  =12\lambda_0d(j-i)\big(12(i+j)+8-6\mu\big)>0 .
\]
For \(\mu=2\) the initial value \(A=-2\) causes no collision,
since \(i+j\ge1\) in this difference. Hence all Vandermonde
blocks are invertible.
Writing \(r=R+1\), the original determinant is
\begin{equation}\label{eq:det}
 \left(\prod_{d,\mu,j} B_{d,\mu,j}\right)32^{\,r\abs S}
 \prod_{d,\mu}\prod_{0\le i<j\le R}
      (\rho_{d,\mu,j}-\rho_{d,\mu,i})\ne0 .
\end{equation}

Suppose that \(\mathbf X\) satisfies a nonzero polynomial relation
over \(F_2\). Choose one of least total degree, say \(P\). All
selected derivations kill \(F_2\). Applying them to the relation
gives the action matrix times \(\nabla P(\mathbf X)\) equal to
zero. By \eqref{eq:det} each partial derivative vanishes at
\(\mathbf X\). A nonzero constant cannot give a relation and the
characteristic is zero. At least one partial derivative is
therefore a nonzero polynomial of smaller degree, a contradiction.
This proves algebraic independence over \(F_2\).

\section{Return to the original field}\label{sec:return}
\begin{lem}\label{lem:embed}
Replacing the convergent series in \(E\) by the corresponding
series in an independent formal variable \(T\) gives an injection
\(\cR_3\hookrightarrow\cI((T))\) sending \(\cR_2\) into
\(\cI_2((T))\).
\end{lem}
\begin{proof}
Collect any expression into a finite sum
\(\sum_i r_i(Z)f_i(E)\) with \(r_i\in\cI\) and \(f_i\) convergent
Laurent series. Suppose the expression vanishes as a germ on the
positive axis. If its formal expansion has a first nonzero
coefficient \(b_n(Z)\), divide by \(E^n\). Each \(r_i\) is
polynomially bounded there by Lemma~\ref{lem:unique}. The tails
of the finitely many series give
\[
 \abs{b_n(1+x)}\le C(1+x)^p e^{-\delta x}
 \qquad (x\to+\infty).
\]
This contradicts the same lemma. The substitution is therefore
well defined. Conversely, if every formal coefficient is zero as
a germ, choose one connected neighborhood of the ray sufficiently
far out on which the finite list of \(r_i\)'s is defined. The
identity theorem makes every zero coefficient vanish throughout
that neighborhood. Convergence of the \(f_i\)'s then recovers the
zero germ. This proves injectivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In \(\Frac(\cI)((T))\), the entries of \(\mathbf X\) are still
algebraically independent over \(F_2((T))\). Indeed they are
independent of \(T\), so any relation would yield a nonzero
polynomial relation over \(F_2\) by extracting a coefficient
of \(T\).

By \eqref{eq:lower}, \eqref{eq:diffword} and Lemma~\ref{lem:embed},
the original functions and their first \(R\) derivatives are
obtained from \(\mathbf X\) by a block triangular affine change
over \(F_2((T))\). At derivative order \(k\) the diagonal entry is
\begin{equation}\label{eq:diag}
 d^{-3/2}J^{-9/2}\left(\frac{M^2x^2}{2\pi}\right)^k\ne0 .
\end{equation}
This is the unique term from \eqref{eq:path} placing all \(k\)
derivatives on \(Y_{d,\mu}\). Differentiating the remaining factors
produces lower orders, with coefficients in the same field. The
change is invertible.

Finally a formal Puiseux relation in \eqref{eq:result} uses only
finitely many generators and derivatives of \eqref{eq:field}.
Clear their denominators. All resulting series have a common
exponent denominator and converge at the cusp at infinity.
The identity thus holds on an open subset of \(\HH\), and
holomorphy extends it to the path \eqref{eq:path}. A coefficient
that was nonzero remains a nonzero germ there, since vanishing
on a tail of that path would force vanishing on \(\HH\) by the
identity theorem. Lemma~\ref{lem:embed} preserves this coefficient
and the relation. Inverting \eqref{eq:diag} produces a nonzero
relation on \(\mathbf X\), a contradiction.
\end{proof}

\appendix
\section{The joint Abel limit on the dual lattice}\label{app:dual}
The real Gaussian proof of Lemma~\ref{lem:abel} does not assign
an order to complex coordinates. We give a finite-time identity
that works for an independent complex shift. It also distinguishes
a regular dual value on a wall from convergence of the original
half-line series.

\subsection{The finite-time identity}
Fix a composition and an admissible \(d\) in \eqref{eq:ordered}.
Put \(s=\tau d+hz\), \(u=s-k\) and assume \(s_i\notin\ZZ\).
Strip off \(\prod H_{n_j}\) and
\(M_0=q^{d\tr Gd/2}w^{-L\tr d}\). For \(\gamma\in\CC\), set
\begin{equation}\label{eq:auxdual}
 \cD_T=
 \sum_{k\in\ZZ^e}e^{2\pi i k\tr\alpha}
 \left(\prod_i\frac{-1}{2\pi i u_i}\right)
 \exp\left(-\frac{\pi}{2T}u\tr Gu+
                \frac{6\pi i\gamma}{T}L\tr u\right).
\end{equation}
The quadratic form is bilinear. Take \(\gamma=X\) for the physical
slice and \(\gamma=z/(2i)\) on the slice \(\zeta=0\).
After restoring \(M_0\) the real quadratic part in \(d,k\) is
\[
 -\pi Y\left(1-\frac{Y}{2T}\right)d\tr Gd
 -\frac{\pi}{2T}\big((\Re\tau)d-k\big)\tr G\big((\Re\tau)d-k\big).
\]
The remaining terms are at most linear. This proves absolute
convergence at fixed \(T\ge Y\) off the poles. The bound weakens
with \(T\), so a separate estimate is needed for the limit.

For a set \(J\) of \(j\) edges let \(G_J,L_J\) denote the
principal submatrix and subvector. For \(j>0\) define
\begin{align*}
 g_{J,T,\gamma}(x)
 &=\frac{(2T)^{j/2}}{\sqrt{\det G_J}}\,
   \exp\big(-2\pi T (x+3\gamma L_J/T)\tr
                        G_J^{-1}(x+3\gamma L_J/T)\big),\\
 I_{J,T}(p)&=\int_{\RR^j}g_{J,T,\gamma}(v-p)
                    \prod_{i\in J}(A(v_i)-A(p_i))\dd v ,\\
 R_{J,T}&=\sum_{p\in\ZZ^J+\alpha_J}
            e^{2\pi i s_J\tr p} I_{J,T}(p),\qquad
 C_i=\frac{e^{2\pi i\alpha_i s_i}}{1-e^{2\pi i s_i}} .
\end{align*}
Set \(R_{\varnothing,T}=1\). We claim that
\begin{equation}\label{eq:cuts}
 \cD_T=\sum_{J\subseteq\{1,\ldots,e\}}R_{J,T}\prod_{i\notin J}C_i .
\end{equation}

First let \(\gamma\) be real and \(\Im s_i\ne0\) for all \(i\).
With \(D_i=\ind_{\Im s_i<0}\), consider on \(\RR^e\)
\[
 f(p)= e^{2\pi i s\tr p}\int_{\RR^e}
   g_{\mathrm{all},T,\gamma}(v-p)\prod_i(A(v_i)-D_i)\dd v .
\]
It is Schwartz. Split the exponential into the factor in \(v\)
and the inverse factor in \(v-p\). The former times the half-line
kernel has all absolute moments. The latter times the Gaussian
is Schwartz with all derivatives. The usual polynomial-weight
convolution bounds prove the assertion and justify the integral
interchanges.

Take the Fourier kernel \(e^{-2\pi i k\tr p}\) and put \(x=v-p\).
The \(v\) integrals each give \(-1/(2\pi i u_i)\), including
the signed negative half-line. The remaining Fourier kernel is
\(e^{-2\pi i u\tr x}\). The Gaussian has mean \(-3\gamma L/T\),
giving the positive phase in \eqref{eq:auxdual}. The Fourier
transform at complex frequency follows by entire continuation.
Poisson summation on \(\ZZ^e+\alpha\) now gives \(\cD_T\).

For this fixed \(d\) split each factor into
\(A(p_i)-D_i\) and \(A(v_i)-A(p_i)\). Integrating out the
unselected \(v\) coordinates gives the marginal with covariance
\(G_J/(4\pi T)\). For each unselected edge the sum over
\(p_i=\alpha_i+n\) uses \(n\ge0\) on the positive side, and
\(n\le-1\) with a minus sign on the negative side. Both geometric
sums equal \(C_i\), also when \(\alpha_i=0\).
This proves \eqref{eq:cuts} for real shifts off the walls.
The estimates below give absolute and locally uniform convergence
of the correction sums at every fixed \(T>0\). Both sides are
entire in \(\gamma\) and continuous for \(s_i\notin\ZZ\).
Continuation first in \(\gamma\), then to the walls in \(s\),
proves the claimed identity.

\subsection{Uniform error after summing the original lattice}
Work on a compact set of \((\tau,z)\) away from the lattice and
vertex poles, with \(\gamma\) bounded. For \(J\ne\varnothing\),
write \(H=G_J^{-1}, b=3\gamma L_J\). For real \(x\),
\[
 \Re\big((x+b/T)\tr H(x+b/T)\big)
 \ge\tfrac12 x\tr Hx-
        \frac{\|\Re b\|_H^2+\|\Im b\|_H^2}{T^2}.
\]
Thus for \(T\ge1\),
\(\abs{g_{J,T,\gamma}(x)}\le C T^{j/2}e^{-cT\|x\|^2}\),
with a similar bound at any fixed positive time.
On the correction support each \(\abs{v_i-p_i}\ge\abs{p_i}\).
Use half the Gaussian for this bound and integrate the rest.
Completing a square to absorb the frequency factor gives
\begin{equation}\label{eq:dualerrors}
 \begin{aligned}
 \abs{I_{J,T}(p)}&\le C e^{-aT\|p\|^2},\\
 \abs{e^{2\pi i s_J\tr p}I_{J,T}(p)}
 &\le C e^{C_1(1+\|d\|^2)/T}e^{-aT\|p\|^2/2}.
 \end{aligned}
\end{equation}
Here \(2\pi\|\Im s\|\le C(1+\|d\|)\).
Every nonzero lattice vector has a coordinate of absolute value
at least \(1/N\). Retain half of the last Gaussian for summation.
The full contribution with \(p\ne0\) is bounded by
\(C e^{C_1(1+\|d\|^2)/T}e^{-aT/(4N^2)}\).

The zero vector occurs precisely if \(\alpha_J=0\).
Its correction is \((-1)^j\) times an integral on the negative
orthant. With \(y=\sqrt T v\) the displacement becomes
\(3\gamma L_J/\sqrt T\). Along the line segment joining it to
zero the first displacement derivatives have an integrable
bound \(C(1+\|y\|)e^{-c\|y\|^2}\), valid also for complex shifts.
Thus
\[
 I_{J,T}(0)=(-1)^j\pi_J+O(\abs\gamma/\sqrt T).
\]
The first term is exact for \(\gamma=0\).
The unselected \(C_i\)'s are uniformly bounded since
\(0\le\alpha_i<1\) and the finitely many remaining \(d_i\)'s
with \(\abs{\Im s_i}<1\) stay off the poles.
Now \(\abs{M_0}\le C e^{-c_0\|d\|^2}\).
For \(T\) large, \(C_1/T\le c_0/2\). We conclude that
\begin{equation}\label{eq:dualend}
 \cD_\infty=\sum_{\substack{J\subseteq\{1,\ldots,e\}\\
                              \alpha_J=0}}
 (-1)^{|J|}\pi_J\prod_{i\notin J}C_i,\qquad
 \sum_d \abs{M_0(\cD_T-\cD_\infty)}
   \le C(\abs\gamma/\sqrt T+e^{-c'T}).
\end{equation}
The sum uses the original congruence on \(d\). Bounded vertex
factors and the finite composition sum preserve the bound.
Equation~\eqref{eq:dualend} is precisely \eqref{eq:expand}
with the unmarked coordinates summed as fractions.
The block calculation in \eqref{eq:blockweight} gives the
same endpoint on walls by continuation of those fractions.

For fixed \(\tau\) and small \(0<\abs z<\epsilon\),
\(zC_i\) is uniformly bounded. Also \(z^{2n-1}H_n\) is bounded.
The vertex orders sum to \(2N-e-1\). Every error term has at
least one selected edge, leaving at most \(e-1\) fractions.
Multiplying the restored difference by \(z^{2N-1}\) therefore
gives \(O(\abs z(\abs\gamma/\sqrt T+e^{-c'T}))\) uniformly,
in particular at \(\gamma=z/(2i)\). Multiplication of the
endpoint by \((w-w^{-1})\eta^{4N}\) yields exactly
\((\eta^N B_{N,\lambda})W_{N,\mu}\).

\subsection{Two boundary tests}
For \(N=2\), composition \((1,1)\), \(\mu=\lambda=0,\ d=0\),
take \(\tau=i\) and \(z=\sqrt2/100\) real. Then \(s=4z\notin\ZZ\).
The dual sum is regular. Using the convention \(D_i=0\) at the
wall in the original half-line series would give \(K_T\to1\)
as the integer \(p\to+\infty\) at fixed \(T\), and the monomial
has modulus one. The terms fail to tend to zero.

Instead take \(X>0\) and \(p=0\), still at \(d=0\).
Here \(G=1/2,\ L=1,\ h=4\). Formula~\eqref{eq:KT} gives
\[
 K_T(0,0)=\Phi(-3X\sqrt{8\pi/T})
          =\tfrac12-\frac{6X}{\sqrt T}+O(T^{-3/2}).
\]
At \(\tau=i,\ z=i/100\), the differences for \(p=0\) have the
same leading term at every even \(d\), since \(D_i\) cancels.
The weights \(q^{d^2/4}w^{-d}\) are positive and the common
vertex factor is nonzero. The \(p\ne0\) correction is exponentially
small by \eqref{eq:dualerrors}. Thus even the full rank-two
stack sum can have an error of order \(T^{-1/2}\).

\section{Two variations and a terminal residue}\label{app:paths}
Here we relate the four-term expression in \eqref{eq:trace}
to paths in the punctured plane. Use \(\xi\) for the Laplace
density variable, initially on its positive ray. For the words
in \eqref{eq:top} the possible finite singularities lie on
\(\delta\ZZ\). Write \(G_0=\Gamma(3/2)\), \(F_a=I_{(a,3/2)}\)
and use hats for the densities. By \eqref{eq:density} or
\eqref{eq:diffword},
\begin{equation}\label{eq:lap}
 \widehat F_a(\xi)=\frac{\sqrt\xi}{G_0(\xi+a)},\qquad
 \widehat I_{a,U}(\xi)=
 \frac{\int_0^\xi\sqrt{\xi-u}\,\widehat I_U(u)\dd u}
      {G_0(\xi+a+\abs U)}\quad(U\ne\varnothing).
\end{equation}
Approach each designated point from above. The variation is the
value after one counterclockwise turn minus the original value.
Following a variation move that point to the new origin.
For the word \(abc\) the three locations in the original
coordinate are \(-c,-(b+c),-(a+b+c)\).

The substitution \(u=\xi\sin^2\theta\) gives the two-letter
density used in \cite[Section 4]{HelThree} and hence
\begin{equation}\label{eq:twolap}
 \begin{aligned}
 \widehat I_{a,b}(\xi)
   &=\frac{4(\xi/2+b-\sqrt{b(b+\xi)})}{\xi+a+b},\\
 \Var_{-b}\widehat I_{a,b}(-b+v)&=c_b\widehat F_a(v),\qquad
 2\pi i\,\Res_{v=-a}\widehat F_a(v)=-c_a .
 \end{aligned}
\end{equation}
The last sign follows from \(\sqrt{-a}=i\sqrt a\) on approach
from above. For three letters put \(v=\xi+c,\ p=\sqrt\xi\),
\(Q=\sqrt{v+b}\), \(t=p/\sqrt c\). Inserting
\eqref{eq:twolap} into \eqref{eq:lap}, putting \(s=u+c\)
and splitting the rational term \((s+c)/(2(s+b))\) gives
\begin{equation}\label{eq:threelap}
 \begin{aligned}
 L(v)&=(v+2b)\arctan t-ct
       -2\sqrt b\,Q\arctan(\sqrt b\,t/Q),\\
 R(v)&=p^3/3+(c-b)\big(Q\operatorname{artanh}(p/Q)-p\big)
                        -\sqrt c\,L(v),\\
 \widehat I_{a,b,c}(\xi)&=\frac{4R(v)}{G_0(v+a+b)} .
 \end{aligned}
\end{equation}
Indeed \(L(v)=\int_c^v\sqrt{s(v-s)}(s+b)^{-1}\dd s\).
With \(y=\sqrt{(v-s)/s}\) the integrand after reversal becomes
\[
 \frac{2v^2 y^2}{(1+y^2)^2(v+b+by^2)}
 =\frac{2(v+b)}{1+y^2}-\frac{2v}{(1+y^2)^2}
                     -\frac{2b(v+b)}{v+b+by^2}.
\]
Integration from zero to \(t\) gives the expression above.

As \(v\to0\) from above, both arctangent arguments tend to \(i\).
Since
\[
 1+t^2=v/c,\qquad
 1+bt^2/Q^2=(b+c)v/[c(v+b)],
\]
the numerator in the logarithmic formula for each arctangent
has a simple zero. Each arctangent increases by \(\pi\).
The other terms are regular locally. Substitution gives
\begin{equation}\label{eq:variation}
 \Var_{-c}\widehat I_{a,b,c}(-c+v)
               =-c_c\,\widehat I_{a,b}(v).
\end{equation}
The two variations followed by a small positive contour integral
therefore have signs \(-,+,-\) and yield \(c_ac_bc_c\).
The terminal pole is simple. A third variation of its function
value would give zero.

If the first location hits a two-letter suffix sum, the singular
part at \(Q=0\) is a constant times \(Q/(v+a+b)\).
Indeed the two inverse functions with unbounded arguments in
\eqref{eq:threelap} have expansions in odd powers of the
reciprocal argument plus a constant. After translating this
variation the only possible further nonzero finite singularity
is a pole, whose function value has zero variation. Hitting the
total sum first also gives zero variation.

On any fixed finite-length piecewise smooth path avoiding
\(\delta\ZZ\), the distance from that lattice is positive.
The radicals and reciprocals of nonzero denominators in
\eqref{eq:threelap} have polynomial bounds in \(1+a+b+c\).
For the logarithmic arguments and their reciprocals the same
bounds follow from the preceding two identities and
\(1-p^2/Q^2=(b+c)/(v+b)\). Integrating the logarithmic derivatives
along the path bounds the continued logarithms polynomially
as well. These estimates persist on short extensions to nearby
points. Exponential decay in \eqref{eq:top} then gives local
normal convergence, permitting the variations and contour
integrals termwise.

One ordered reading alone can see products of lower depth.
For example partitioning the product \(F_a I_{b,c}\) into
orders gives \(abc,bac,bca\), counted with multiplicity.
The four-term combination in \eqref{eq:trace} cancels them.
Sections~\ref{sec:jump} and \ref{sec:rank} supply the
relation-preserving derivation and extend this cancellation
to all lower-field rational expressions.

For the same-scale entry of \eqref{eq:rows}, after removing
\(J^{-9/2}\) and the common exponential, the value is
\begin{equation}\label{eq:read}
 d^{-3/2}\frac{81}{32\pi^3}m_\mu c_a c_b c_c
             =\frac{27}{2}m_\mu\abs{12j+4-3\mu}.
\end{equation}
At scale one, using \(\lambda_0\) as the unit, the first
three paths and the first two rows of values are
\[
 \begin{array}{c@{\qquad}c@{\qquad}rr}
 \toprule
 \mu&\text{locations at }j=0&j=0&j=1\\
 \midrule
 0&(-6,-8,-24)&216&864\\
 1&(-6,-8,-9)&27&351\\
 2&(-6,-8,-12)&108&540\\
 \bottomrule
 \end{array}
\]
These are normalized contour readings of the top densities.
The original Fourier coefficients are a different quantity.

\section{Checks on exponent and flux conventions}\label{app:normal}
\subsection{The rank-four exponent}
For a split with larger or equal child \(r\), set
\(\ell=\mu/4-m/r\). Equations \eqref{eq:balances} and
\eqref{eq:gap} give
\[
 p=r\ell,\qquad
 \Delta=\frac{2r}{4-r}\ell^2 .
\]
In particular the \(3+1\) cross term contains \(q^{-6\ell^2}\).
We record a convergence check because a different exponent
appears in the first line of \cite[(F.15)]{AMP}, version 2.

Use the convention of that reference with \(\tau=iY\) and
additive elliptic variable \(iX\), where \(X,Y>0\).
Their \(\beta\) equals \(-X/Y\). Set the two fluxes there to
zero. Taking the printed \(q^{-12\ell^2}\) literally and using
their (A.13) and (F.16), the first inner sum, apart from its
common factors, has terms
\begin{equation}\label{eq:tail}
 \begin{aligned}
 E_1(t)&=2\int_0^t e^{-\pi s^2}\dd s,\\
 M_\ell&=E_1\big(2\sqrt{6Y}(\ell-3X/Y)\big)-\sgn\ell,\\
 T_\ell&=e^{24\pi Y\ell^2}
      \left(e^{-72\pi X\ell}M_\ell+e^{72\pi X\ell}M_{-\ell}\right).
 \end{aligned}
\end{equation}
Integration by parts gives
\(1-E_1(t)\sim e^{-\pi t^2}/(\pi t)\) as \(t\to+\infty\).
The first term of \(T_\ell\) dominates the second, yielding
\[
 T_\ell\sim
 -\frac{\exp(72\pi X\ell-216\pi X^2/Y)}
       {2\pi\sqrt{6Y}(\ell-3X/Y)}
 \qquad(\ell\to+\infty).
\]
The terms fail to tend to zero, and \(T_{-\ell}=T_\ell\).
The exponent from the cut identity supplies a further factor
\(e^{-12\pi Y\ell^2}\), restoring absolute convergence of this
sum. This comparison concerns ordinary summation of the specified
line in that version. The proof of Theorem~\ref{thm:main} derives
its exponent directly from the integer coordinates.

\subsection{Two changes of convention}
Under \(w\mapsto-w\) each \(H_n\) acquires the sign \((-1)^n\).
The elliptic exponent in \eqref{eq:balances} reduces modulo two to
\(\sum_j\rho_j n_j k_j\), with
\(\rho_j n_j\equiv(1-N)n_j\bmod2\). After the sign of
\(B_{N,\lambda}\) is removed, the sign exponent of \(P\) is
\(N+(N-1)\mu\). For each product in \eqref{eq:log} the cross
terms pair up because \(r_i M_j=r_j M_i\). Including the sign
of \(w-w^{-1}\), the convention at \(w=-1\) gives
\begin{equation}\label{eq:minus}
 V^{(-)}_{N,\mu}=(-1)^{N+1+(N-1)\mu}V_{N,\mu}.
\end{equation}

For an explicit shifted normalization with double-cover corrections
as in \cite[(A.42)]{BMP}, define
\begin{equation}\label{eq:integer}
 \begin{aligned}
 U_0&=q^{1/2}\left(\frac{V_{4,0}(\tau)}{\eta(\tau)^{12}}
                     -\frac{V_{2,0}(2\tau)}{4\eta(2\tau)^6}\right),\\
 U_1&=q^{7/8}\frac{V_{4,1}(\tau)}{\eta(\tau)^{12}},\\
 U_2&=q^2\left(\frac{V_{4,2}(\tau)}{\eta(\tau)^{12}}
                     +\frac{V_{2,1}(2\tau)}{4\eta(2\tau)^6}\right).
 \end{aligned}
\end{equation}
The factor \(1/4\) comes from the refined coefficient \(1/2\)
times the limit of \((w-w^{-1})/(w^2-w^{-2})\) at one.
For any finite set of dilations the fractional powers of \(q\)
generate only a finite algebraic extension of the coefficient
field. Algebraic independence is preserved by that extension,
as follows from invariance of transcendence degree. On each
finite jet the changes in \eqref{eq:minus} and \eqref{eq:integer}
are invertible triangular affine maps over the extended field.
The same independence conclusion holds for these conventions.

\section*{Finite checks}
As a check of \eqref{eq:C}, take \(1\le d,e\le90\), all three
values of \(\mu,\nu\) and \(0\le j\le12\). For each permutation
of the row triple, divide out the column scale and enumerate
both signed square roots in each slot of \eqref{eq:trees}.
Reject nonintegral \(m,n\) and incorrect parities. This compares
\(5{,}686{,}200\) ordered cases. Of these, \(3{,}510\) have
nonzero multiplicity on the diagonal and \(1{,}755\) below it.
All counts agree with \eqref{eq:C}. The arbitrary-order assertion
uses the exact determinant \eqref{eq:det}.

\clearpage
\section*{Research direction, AI assistance and human review}
Rui Hao directed the investigation of paths around punctures as a means of separating algebraic relations. He proposed studying the rank-four problem at several rational scales.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, literature review, verification code, calculations and preparation of the manuscript. AI tools generated most of the text. Finite checks covered the lattice multiplicities and numerical tests of the transformation and jump formulas. Earlier Lean work addressed parts of the algebraic reduction, including finite-jet matrices and conditional descent. No end-to-end formal verification is claimed.

Rui Hao has checked and understood parts of the work without independently verifying every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}